\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\newcommand{\QQ}{\mathbb Q}

\newcommand{\Res}{\mathrm{Res}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cD}{\mathcal D}
\newcommand{\cM}{\mathcal M}

\title[Fermat determinants and quartic moments]{Fermat determinants and reciprocal moments of quartic binomial sums}
\date{December 29, 2026}
\hypersetup{pdftitle={Fermat determinants and reciprocal moments of quartic binomial sums},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We study four sets of congruences of Zhi-Hong Sun at the bases
$-12288$, $-1024$ and $12^4$. For the last two bases a single comparison
of determinants gives the factorial normalizations at both split and
inert primes. We compare an exterior power of a Fermat Jacobian with
the determinant of a pair of elliptic curves with complex multiplication.
Complex periods fix the ratio of the two de Rham coordinates. Small
inert primes distinguish the remaining quadratic characters. At the first
base a ramified modular correspondence gives an independent calculation
of the supersingular moment. We derive the remaining weights by finite
identities, including the contributions at the last index.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For an odd prime $p$ and a $p$-adic unit $b$ put
\[
 h_k=\frac{(4k)!}{(k!)^4b^k}
 =\binom{2k}k^2\binom{4k}{2k}b^{-k},\qquad
 [g]=\sum_{k=0}^{p-1}h_k g(k).
\]
Write $S=[1]$, $K=[k]$, $M=[k^2]$, $C=[(k+1)^{-1}]$,
$C_2=[(k+1)^{-2}]$ and $T=[(2k-1)^{-1}]$. The square brackets
denote a finite sum with the displayed weight. Denominators divisible
by $p$ are cancelled in $\QQ_p$ before reduction. Indeed $v_p((4k)!)
\ge\lfloor4k/p\rfloor$ while $k!$ is a unit on this interval, so
even the terms at $k=p-1$ and $k=(p+1)/2$ are integral.

The main issue in Conjectures 5.25--5.27 and 5.32 of Z.-H. Sun
\cite[pp.~2756--2757, 2761--2762]{AIMS} is to determine an \emph{absolute}
value in $\Fp$, including its sign. At a supersingular prime a product
formula may determine $SC$ even when $S$ is zero modulo $p^2$. In
that situation one needs the first digit of $C$ independently. We
obtain it from a ramified map at discriminant $-36$ and a common
determinant construction at discriminants $-20$ and $-40$.

\subsection{Main results}
Write $m=(p-1)/2$, $e=(-1)^m$, $\leg{a}$ for the Legendre symbol,
and $n_j(d)=\lfloor jp/d\rfloor$. Put
\[
 B=\binom{\lfloor p/3\rfloor}{\lfloor p/12\rfloor},\qquad
 R_{20}=\binom m{n_1(20)}\binom m{n_3(20)},\qquad
 R_{40}=\frac{\binom m{n_7(40)}\binom m{n_9(40)}
 \binom{n_3(40)}{n_1(40)}}{\binom{n_{19}(40)}{n_2(40)}}.
\]
All factorials here are units. For a unit $X$ write
$U(X)=X-2p-p^2/X$. The variables $x,y$ below are integers in
the specified representations. Only their squares occur. The existence
of the representations follows also from the genus conditions in
\cite[Theorems 1.10--1.12, preprint numbering]{SY}.

\begin{introtheorem}[Discriminant $-36$]\label{th:A}
Let $p>3$ and $b=-12288$. If $p\equiv1,5\bmod12$, take
$(f,\epsilon)=(1,1),(2,-1)$ respectively and $fp=x^2+9y^2$.
Then
\begin{align*}
 C&\equiv\epsilon(-144y^2/f+2p)-p^2\pmod{p^3},\\
 C_2&\equiv\epsilon(-128x^2/f+76p)-p\pmod{p^2},\\
 T&\equiv\epsilon\left(-\frac{13x^2}{4f}+\frac{93p}{64}
                +\frac{25fp^2}{128x^2}\right)\pmod{p^3}.
\end{align*}
For $p\equiv7,11\bmod12$, respectively,
\[
 (C,C_2,T)\equiv
 \begin{cases}
 B^2(-24,-176,3/16),&p\equiv7\bmod12,\\
 B^2(48,352,-3/8),&p\equiv11\bmod12
 \end{cases}\pmod p .
\]
\end{introtheorem}
The proofs are in Sections~\ref{sec:ordinary} and \ref{sec:three}.

\begin{introtheorem}[Discriminant $-20$]\label{th:B}
Let $p\ne2,5$ and $b=-1024$. For $p\bmod20\in\{1,9\}$ take
$f=1$, and for $p\bmod20\in\{3,7\}$ take $f=2$. In these two
cases write $fp=x^2+5y^2$. Then $C\equiv 8R_{20}/5\bmod p$ and
\begin{align*}
 S&\equiv eU(4x^2/f)\pmod{p^3},&
 C&\equiv e(-32y^2/f+2p)-p^2\pmod{p^3},\\
 C_2&\equiv e(32y^2/f-4p)-p\pmod{p^2},\\
 T&\equiv e\left(\frac{31y^2}{2f}-\frac{29p}{16}
                       -\frac{fp^2}{32y^2}\right)\pmod{p^3}.
\end{align*}
In the four remaining classes take $a_r$ in the following table.
\[
 \begin{array}{c|rrrr}
 r=p\bmod20&11&13&17&19\\ \hline
 a_r&4/5&36/5&28/15&84/5
 \end{array}
\]
Then
\begin{align*}
 C&\equiv a_rR_{20}\pmod p,&
 S&\equiv \frac{8p^2}{5a_rR_{20}}\pmod{p^3},\\
 C_2&\equiv \frac{22}3C+(8e-1)p\pmod{p^2},&
 T&\equiv-\frac3{32}C-\frac38 ep\pmod{p^2}.
\end{align*}
\end{introtheorem}
For the proof see Sections~\ref{sec:ordinary}, \ref{sec:inert}
and \ref{sec:finish}.

\begin{introtheorem}[Discriminant $-40$]\label{th:C}
Let $p>5$, $b=12^4$, $r=p\bmod40$ and $\chi=\leg5$.
In the two rows below $a_r$ is the entry under $r$.
\[
\resizebox{0.975\linewidth}{!}{$\begin{array}{c|rrrrrrrr}
r&1&7&9&11&13&19&23&37\\ \hline
a_r&-49/15&-49/5&7/5&833/195&-833/285&-98/555&-49/15&-98/55\\[2pt]
r&3&17&21&27&29&31&33&39\\ \hline
a_r&-21/5&-4446/155&-189/5&-702/5&66/5&1026/5&-462/5&-858/85
\end{array}$}
\]
For every such prime $C\equiv a_rR_{40}\bmod p$.
In the first row take $f=1$ if $r\in\{1,9,11,19\}$ and $f=2$
otherwise. Write $p=fx^2+(10/f)y^2$ and $\epsilon=(-1)^{f-1}$.
Then
\begin{align*}
 S&\equiv\epsilon U(4fx^2)\pmod{p^3},\\
 C&\equiv\epsilon(392y^2/(3f)+2p)-p^2\pmod{p^3},\\
 C_2&\equiv\epsilon(-20176y^2/(9f)+268p/3)-p\pmod{p^2},\\
 T&\equiv\epsilon\left(\frac{883y^2}{27f}-\frac{581p}{324}
                    -\frac{13fp^2}{648y^2}\right)\pmod{p^3}.
\end{align*}
For $r$ in the second row,
\begin{align*}
 C_2&\equiv \frac{22}3C+\left(\frac{256}3\chi-1\right)p\pmod{p^2},\\
 T&\equiv C/216+16\chi p/81\pmod{p^2},&
 SC&\equiv-49p^2/15\pmod{p^3}.
\end{align*}
\end{introtheorem}
See Sections~\ref{sec:ordinary}, \ref{sec:inert} and \ref{sec:finish}.
No prime divides a coordinate in a displayed denominator, by the
norm equation and $p\nmid 2f$. The larger denominators in the
class tables are checked in Section~\ref{sec:finish}.

\subsection{Relation to earlier work}
The unweighted ordinary congruences are due to Sun and Ye \cite{SY}.
Sun \cite[Corollary 2.3, Lemma 2.3 and Sections 4, 6]{SunII}
gives the key product formula, a shift and the ordinary weighted inputs.
In particular the first reciprocal sum through $p-2$ is already
evaluated there. The weight $20k+3$ at $-1024$ is due to
Zudilin \cite{Zudilin}. Sun \cite[Remarks 5.3 and 5.5]{AIMS}
records Z.-W. Sun's earlier predictions at precision $p^2$ and
Cauchy's evaluation in the class $1\bmod20$.
Sun \cite[Theorem, (1)]{SunW} also gives the $10k+1$ congruence at
$12^4$ in both splitting types and points out that it follows from
our earlier multiplier formula \cite[Theorem A, Table 1, row 4]{transfer}.
For a related prefix formula on quartic CM fibres, subject to its
local hypotheses at $p>7$, see \cite[Corollary 3.4]{prefix}.
The row at $-12288$ is also accessible from our previous second moment
\cite[Sections 4.7 and 14.3]{Earlier}. We give a separate proof.
Our earlier comparison at conductor nineteen \cite{PM19} uses a
different pair of periods. The distinguishing features here are the
two ideal classes, the sign of the character and a computation for
both splitting types without a separate ordinary Gauss sum.
For the broader question of expressing Frobenius in terms of $p$-adic
gamma products, compare Ogus \cite{Ogus} on CM elliptic curves and
Fujita's public conference abstract \cite{Fujita} on hypergeometric curves. We cite the latter for context and use no theorem from it.

\section{Proof strategy and dependencies}
The diagram separates the finite shifts from the calculation of the
normalization in the residue field. Dashed boxes denote external inputs,
thin boxes internal steps, and shaded boxes the resulting assertions.
\begin{center}
\begin{tikzpicture}[>=Stealth,box/.style={draw,rounded corners=1pt,align=center,inner sep=4pt,font=\footnotesize,text width=3.75cm},reportnode/.style={box,thick,fill=black!6},ext/.style={box,dashed,draw=citeblue}]
\node[ext] (s) at (0,0) {CM moments\\\cite{SY,SunII,Zudilin}};
\node[box] (f) at (4.6,0) {Finite identities\\Lemma~\ref{shift}};
\node[ext] (x) at (9.2,0) {Modular periods\\\cite{Beu}};
\node[box] (o) at (0,-1.55) {Ordinary transfer\\Section~\ref{sec:ordinary}};
\node[box] (i) at (4.6,-1.55) {Inert relations\\Section~\ref{sec:inert}, \cite{CC,CD}};
\node[box] (a) at (9.2,-1.55) {Ramification\\Section~\ref{sec:three}};
\node[reportnode] (o2) at (0,-3.1) {Ordinary form values\\\ref{th:A}, \ref{th:B}, \ref{th:C}};
\node[reportnode] (i2) at (4.6,-3.1) {Inert shifts and product\\\ref{th:B}, \ref{th:C}};
\node[reportnode] (a2) at (9.2,-3.1) {Inert part of \ref{th:A}};
\foreach \u/\v in {s/o,f/o,f/i,x/a,f/a,o/o2,i/i2,a/a2}{\draw[->] (\u)--(\v);}
\node[ext] (d) at (0,-4.8) {Hodge cycles\\\cite{Del,Bl}};
\node[ext] (p) at (4.6,-4.8) {Chowla--Selberg\\\cite{Gross}};
\node[ext] (k) at (9.2,-4.8) {Coleman's limit\\\cite{Kash}};
\node[box] (c) at (0,-6.35) {CM pair and descent\\Sections~\ref{sec:cm}, \ref{sec:descent}};
\node[box] (r) at (4.6,-6.35) {Period ratio\\Lemma~\ref{ratio}};
\node[box] (g) at (9.2,-6.35) {Fermat coefficient\\Lemma~\ref{coef}};
\node[box] (z) at (4.6,-8.0) {Cartier and character\\Section~\ref{sec:cartier}};
\node[box] (v) at (0,-8.0) {Ordinary $C/S$, inert\\product from above};
\node[reportnode] (t) at (4.6,-9.6) {Tables, inert $S$\\\ref{th:B}, \ref{th:C}, Section~\ref{sec:finish}};
\foreach \u/\v in {d/c,p/r,k/g,c/r,r/z,g/z,c/z,z/t,v/t}{\draw[->] (\u)--(\v);}
\end{tikzpicture}
\end{center}
The CM models in Section~\ref{sec:cm} also supply the reduction type for
Section~\ref{sec:inert}. The character is determined using the elliptic
coefficients alone. None of the target binomial evaluations enters its
determination.

\section{Finite identities}
Put $\sigma=3/16$, $\lambda=256/b$ and $a_k=(4k)!/(256^k k!^4)$.
Write $C^-,C_2^-$ for the sums ending at $p-2$.
\begin{lemma}\label{shift}
For $p>3$ one has $C=C^--p^2\bmod p^3$ and
$C_2=C_2^--p\bmod p^2$. With $A=(\lambda-1)/(\sigma\lambda)$,
\begin{align}
 SC^-&\equiv S^2+AK^2+p^2\pmod{p^3},\label{prod}\\
 -2\sigma C_2^-&\equiv (4/\lambda-4)K+2S-(4\sigma+2)C^-\pmod{p^2},\label{c2}\\
 T&\equiv2\sigma\lambda C^-+2(\lambda-1)K-S\pmod{p^3}.\label{t}
\end{align}
\end{lemma}
\begin{proof}
The first two relations on the separate lines are specializations of
\cite[Corollary 2.3 and Lemma 2.3]{SunII}. We include the calculation
to keep track of both cutoffs. The term ratio reads
\[
 (k+1)^3h_{k+1}=\lambda(k+1/2)(k^2+k+\sigma)h_k .
\]
Lucas' theorem gives $a_p\equiv a_1=\sigma/2\bmod p$.
Substituting $k=p-1$ in the ratio gives $h_{p-1}\equiv-p^3\bmod p^4$,
which proves the endpoint formulas. Write $\theta=\lambda d/d\lambda$,
initially treating $\lambda$ as an indeterminate. Sum the ratio and
its quotient by $k+1$ to obtain
\begin{align}
 p^3h_p&=(\lambda-1)\theta M+\tfrac32\lambda M+
 (\sigma+\tfrac12)\lambda K+\tfrac12\lambda\sigma S,\notag\\
 p^2 h_p&=(\lambda-1)M+\lambda K/2+\lambda\sigma S-\lambda\sigma C/2 .
 \label{m}
\end{align}
Indeed the divided polynomial on the right is
$k^2+k/2+\sigma-\sigma/(2(k+1))$.
Define $E=(1-1/\lambda)(2SM-K^2)+SK+\sigma S^2$.
The derivative of $2SM-K^2$ under $\theta$ is $2S\theta M$.
Thus
\[
 (\theta+1)E=3SM+2(1-1/\lambda)S\theta M+
 (1+2\sigma)SK+\sigma S^2=2p^3a_p\lambda^{p-1}S.
\]
The expression $E$ is polynomial. Division coefficient by coefficient gives
\[
 E=2p^3a_p\sum_{k=0}^{p-1}\frac{a_k\lambda^{p-1+k}}{p+k}
 \equiv 2p^2a_p\lambda^{p-1}\equiv p^2\sigma\pmod{p^3}.
\]
By \eqref{m},
$\sigma(SC-S^2-AK^2)=E-2p^2a_p\lambda^{p-1}S$,
so replacing $C$ by $C^-$ proves \eqref{prod}.
Dividing the recurrence by $(k+1)^2$ instead gives
\[
 ph_p=(\lambda-1)K-\lambda S/2+\lambda(1/2+\sigma)C
                     -\lambda\sigma C_2/2 .
\]
Multiply by $4/\lambda$ and use $4ph_p/\lambda\equiv 2p\sigma\bmod p^2$.
The endpoint of $C_2$ cancels this term, yielding \eqref{c2}.
Finally with $J_k=4k^2 h_k/(2k-1)$ one finds
\[
 J_{k+1}-J_k=(2\lambda k+2\lambda\sigma/(k+1)
                   -2k-1-1/(2k-1))h_k .
\]
Here $J_0=0$ and $J_p\equiv-2p^2\lambda\sigma\bmod p^3$.
Summation and the endpoint of $C$ prove \eqref{t}.
\end{proof}

\section{Ordinary transfer}\label{sec:ordinary}
For $p>3$ in the ordinary cases of the three theorems let
$Y=y^2/f$ with the respective $f$. In Theorem~\ref{th:B} put $\epsilon=e$.
Set $L=4p-W$, with the following data:
\[
\begin{array}{c|rrrcrrr}
 b&\lambda&r&W&L& D=1+Ar^2&u=(4/\lambda-4)r&v=2(\lambda-1)r\\ \hline
 -12288&-1/48&3/28&36Y&4x^2/f&4&-21&-7/32\\
 -1024&-1/4&3/20&20Y&4x^2/f&8/5&-3&-3/8\\
 12^4&1/81&1/10&40Y&4fx^2&-49/15&32&-16/81
\end{array}
\]
Sun and Ye \cite[Theorems 1.10, 1.11 with $m=5$, 1.12 with $m=5$]{SY}
give $S\equiv\epsilon U(L)\bmod p^3$. In the same order,
\cite[Theorem 4.5, Lemma 4.1 and Theorem 6.6]{SunII} give
$K\equiv r(\epsilon p-S)\bmod p^3$. The sign at the first base is
$(p/3)$, at the second it is $e$ by \cite{Zudilin}, and at the third
it is $\leg{-2}$. Checking the displayed residue classes gives the
stated values. The restrictions $p>3$, $p>5$, and $\leg{-10}=1$
in these three inputs hold in the respective cases, with $p=3$
treated below. The factor $28$ is a unit in the first ordinary branch.
The norm equations give $p\nmid WL$. Since $L=4p-W$,
\[
 S\equiv\epsilon(-W+2p+p^2/W),\quad
 C^-\equiv DS-2(D-1)\epsilon p+Dp^2/S
       \equiv\epsilon(-DW+2p)\pmod{p^3}.
\]
The middle substitution is \eqref{prod} divided by the unit $S$.
It recovers the three corresponding evaluations in
\cite[Theorems 4.6, 4.1, 6.6]{SunII}. Inserting these expressions in
\eqref{c2} and \eqref{t} yields
\begin{align*}
 C_2+p&\equiv \epsilon\left(
 \frac{2-u-(4\sigma+2)D}{2\sigma}W+
 \left(4+\frac{u}{2\sigma}\right)p\right)\pmod{p^2},\\
 T&\equiv\epsilon\left((1+v-2\sigma\lambda D)W+
 (4\sigma\lambda-v-2)p-(1+v)p^2/W\right)\pmod{p^3}.
\end{align*}
For ease of verification the coefficients of $W,p$ in the first
bracket and of $W,p,p^2/W$ in the second are
\[
\begin{array}{c|rr|rrr}
 -12288&32&-52&13/16&-115/64&-25/32\\
 -1024&8/5&-4&31/40&-29/16&-5/8\\
 12^4&-2522/45&268/3&883/1080&-581/324&-65/81
\end{array}
\]
For the first row use $W=4p-4x^2/f$ and $p^2/W\equiv-p^2/L\bmod p^3$.
The other rows use $W$ directly. This proves the ordinary form
evaluations asserted in Theorems~\ref{th:A}--\ref{th:C}.
At $p=3$ only Theorem~\ref{th:B} applies. The three terms are
$1,24/(-1024),2520/1024^2$. Direct cancellation gives
$(S,C,T)\equiv(22,1,5)\bmod27$, $C_2\equiv2\bmod9$,
agreeing with $x=y=1$, $f=2$, $R_{20}=1$.

\section{A ramified correspondence at discriminant minus thirty-six}\label{sec:three}
Suppose $p\equiv7,11\bmod12$. One route uses the second moment
$M/B^2=-9/196,18/196$ modulo $p$, respectively, in
\cite[Section 14.3, row 16]{Earlier} for $p>23$. We give the
underlying calculation separately to account for the local conditions.

\subsection{Transport of a truncated polynomial}
Let $\eta$ be the Dedekind eta function and $j$ the classical modular
invariant with leading term $q^{-1}$ for $q=\exp(2\pi i\tau)$.
Put
\[
 H=(\eta(2\tau)/\eta(\tau))^{24},\quad h=(\eta(3\tau)/\eta(\tau))^{12},
 \quad t=\frac{H}{(1+64H)^2},\quad s=1/J,\quad J=j(3\tau).
\]
The genus-zero formulas are
\[
 j=j_2(H)=\frac{(1+256H)^3}H
   =j_3(h)=\frac{(1+27h)(1+243h)^3}h,\qquad
 J=\frac{(1+27h)(1+3h)^3}{h^3}.
\]
Indeed the eta quotients are modular functions on the respective
$X_0(N)$ by the eta transformation law. Each has one simple zero at
infinity and one simple pole at zero, since Fricke takes them to
$1/(4096H)$ and $1/(729h)$. Both expansions for $j$ have polar
part $q^{-1}$ and constant term $744$ at infinity. At zero, substitute
the Fricke transforms, $H=q+24q^2+O(q^3)$ and
$h=q+12q^2+90q^3+O(q^4)$, obtaining polar parts $q^{-2}$ and
$q^{-3}$. The differences are holomorphic on the compact curves
and vanish at infinity. The third formula follows by Fricke at level three.

Write $F_4(t)=\sum_{k\ge0}(4k)!t^k/k!^4$ and
$F_6(s)=\sum_{k\ge0}(6k)!s^k/((3k)!k!^3)$.
The period parametrizations \cite[Sections 9.2 and 9.4]{Beu} give
$tF_4^4=(\eta(\tau)\eta(2\tau))^8$ and $F_6(s)^2=E_4(3\tau)$.
Using $E_4(\tau)^3=j\eta(\tau)^{24}$ gives
$E_4(\tau)/F_4(t)^2=(1+256H)/(1+64H)$ by the constant term.
Also $E_4(3\tau)^3/E_4(\tau)^3=Jh^2/j$, whence
\[
 F_6(s)^2=L F_4(t)^2,\qquad
 L=\frac{1+3h}{1+243h}\frac{1+256H}{1+64H}.
\]
Denote the truncations through $p-1$ by $P,Q$, respectively.
The multinomial Lucas congruence factors each coefficient at
$k=ap+b'$, $0\le b'<p$, into those at $a,b'$ modulo $p$.
A carry from the units column makes both sides zero. In the sextic
multinomial a carry in $3b'$ already forces one from its other
three entries $b',b',b'$. Without a carry all digits split. Thus
$F_4(t)^{1-p}=P(t)$ and $F_6(s)^{1-p}=Q(s)$ modulo $p$, so
\begin{equation}\label{transport}
 P(t)=L^m Q(s)\quad\text{in characteristic }p.
\end{equation}
Both $\Fp(H)$ and $\Fp(h)$ embed by cusp expansion into
$\Fp((q))$ and have degrees three and four over $\Fp(j)$ by the
rational formulas above. The compositum has degree divisible by
both and at most twelve. Their tensor product over $\Fp(j)$ is
therefore a field, and the rational identity holds on every regular branch.

\subsection{The second derivative}
Take $w^2=3$, $H_0=-(97+56w)/64$, $h_0=(3+2w)/9$.
Substitution gives $j_2(H_0)=j_3(h_0)=76771008+44330496w$,
$t_0=-1/12288$, $J_0=1728$ and $L_0=w/24$.
For $v=t/t_0-1$ one obtains
\begin{align*}
 J-1728&=(27h^2-18h-1)^2/h^3,\qquad
 \frac{dh}{dv}(0)=\frac{j_2'(H_0)t_0}{j_3'(h_0)t'(H_0)},\\
 \frac{ds}{dv}(0)&=0,\qquad
 U_0=\frac{1}{s_0}\frac{d^2s}{dv^2}(0)
 =-\frac{2(54h_0-18)^2}{1728h_0^3}
       \left(\frac{dh}{dv}(0)\right)^2=-\frac{9w}{49}.
\end{align*}
The coordinate changes are valid away from $2,3,7,11,23$.
The norms of $1+64H_0,1+256H_0,1+27h_0,1+243h_0$ are
$-192,-759,-8,-2024$, that of $t'(H_0)$ is $-49/1769472$,
and those of $j_2',j_3'$ are $15628362194092032$ and
$824151912579072$, respectively, supported on these primes.

Write $p=12l+r$ with $r=7,11$, so $\lfloor p/6\rfloor=2l+1$.
For the Legendre polynomial normalized by $P_d(1)=1$, one has
\begin{equation}\label{clausen}
 P_d(\sqrt{1-z})^2=\sum_{k=0}^d
 \frac{(-d)_k(d+1)_k(1/2)_k}{k!^3}z^k,
\end{equation}
where $(x)_k=\prod_{j=0}^{k-1}(x+j)$.
Indeed the Legendre equation gives the series
$\mathstrut{}_2F_1(-d/2,(d+1)/2;1;z)$ at $z=0$ and Clausen's square
formula gives \eqref{clausen}. For $d=2l+1$, $\{-d,d+1\}$
reduces to $\{1/6,5/6\}$ modulo $p$, and the later sextic
coefficients vanish through $p-1$. Hence $Q(s)=P_d(\sqrt{1-1728s})^2$.
Its value at $s_0$ vanishes and $s_0 Q'(s_0)=-E^2$, where by the
coefficient of $X$ in Rodrigues' formula
\[
 E=P_{2l+1}'(0)=(-1)^l(2l+1)\binom{2l}{l}4^{-l}.
\]
Differentiate \eqref{transport} in $v$. Terms with derivatives
of $L$ vanish since $Q(s_0)=s'(0)=0$. Therefore $S=K=0$ and
$M-K=-U_0 L_0^m E^2$ modulo $p$. Equation~\eqref{m} gives
\begin{equation}\label{evalue}
 C\equiv(1568/3)M\equiv96\leg{24}3^{(p+1)/4}E^2\pmod p.
\end{equation}

\subsection{Two factorial reductions}
For $x\in\Fp$ write $a(x)\in\{1,\ldots,p\}$ for its positive
representative and $g(x)=(-1)^{a(x)}(a(x)-1)!$. Wilson's theorem
and the quotient $g(x+1)/g(x)=-x$ for $x\ne0$, $-1$ for $x=0$ give
\[
 g(x)g(1-x)=(-1)^{a(x)},\qquad
 \prod_{j=0}^{b'-1}g(x+j/b')=
 g(b'x)(b')^{1-a(b'x)}\prod_{j=1}^{b'-1}g(j/b')
 \quad(b'=2,3).
\]
For the second formula both sides agree at zero since $g(0)=1$.
Translation by $1/b'$ multiplies both sides by $-x$ for $x\ne0$ and
by $-1$ at zero, proving it throughout the field.
Set $G_j=g(j/12)$, $a_j=a(j/12)$, $s_j=(-1)^{a_j}$.
Cancellation of $(2l)!$ in the ratio gives, for $u=\lfloor r/3\rfloor$,
\[
 \frac{B^2}{E^2}=16^l\left(\frac{(4l+u)!\,l!}{(3l+u)!(2l+1)!}\right)^2
 \equiv16^{l+1}
 \begin{cases}
 (G_8G_5/(G_3G_{10}))^2,&r=7,\\
 (G_4G_1/(G_3G_2))^2,&r=11.
 \end{cases}
\]
Here $(3l+u)!$ corresponds up to sign to $g(5/4)=-G_3/4$.
Triplication at $1/12$ and duplication there, with reflection, yield
\[
 G_1G_5=s_3G_4G_8G_3^2\,3^{1-a_3},\qquad
 G_1/G_5=s_5G_6G_2\,2^{1-a_2}.
\]
Divide these formulas for $G_5^2$ and multiply them for $G_1^2$.
Use $G_2G_{10}=s_2$, $G_4G_8=s_4$, $G_6^2=s_6$ and
$G_4G_{10}=G_6G_8\,2^{1-a_8}$,
$G_2G_8=G_6G_4\,2^{1-a_4}$. The resulting two expressions are
\[
 16^{l+1}3^{1-a_3}
 \begin{cases}
 s_3s_5s_2s_6\,2^{a_2+a_8-2},&r=7,\\
 s_3s_5\,2^{a_4-a_2},&r=11 .
 \end{cases}
\]
In the first case $(a_3,a_5,a_2,a_6,a_8)=(3l+2,l+1,10l+6,6l+4,4l+3)$,
in the second $(a_3,a_5,a_2,a_4)=(3l+3,5l+5,2l+2,4l+4)$.
Thus the combined signed powers of two are $-4\leg2$ and $2\leg2$,
respectively, and $3^{1-a_3}=\leg3\,3^{(p+1)/4}$ in $\Fp$.
Comparing with \eqref{evalue} gives $C/B^2=-24,48$. The shifts
\eqref{c2}, \eqref{t} now give $C_2=22C/3$, $T=-C/128$.
The excluded inert primes give directly
\[
\begin{array}{c|rrr}
 p&7&11&23\\\hline
 (C,C_2,T)\bmod p&(4,6,5)&(4,0,1)&(6,21,19)
\end{array}
\]
by direct cancellation in the three defining sums.
This completes Theorem~\ref{th:A}.

\section{The two pairs of CM elliptic curves}\label{sec:cm}
Throughout the next sections $p>5$. Use $d=20,40$ for the positive
absolute discriminant, with $b=-1024,12^4$ respectively. Put
$k_0=\QQ(\sqrt{-d})$, $L_0=\QQ(\sqrt5)$, $w=\sqrt{1-\lambda}$,
$t=(1-w)/2$, $t'=1-t$. Here $w=\sqrt5/2,4\sqrt5/9$ respectively.
For $i=t,t'$ define
\[
 E_i:\ Y^2=f_i(X)=X^3+X^2+iX/4,\qquad
 \Delta_i=i^2(1-i),\qquad j_i=64(4-3i)^3/(i^2(1-i)).
\]
Both discriminants are units at $p$ since $tt'=\lambda/4$ and
$t+t'=1$. These curves represent the two classes of elliptic curves
with multiplication by the full ring of integers of $k_0$.
Indeed \cite[Section 9.2]{Beu} gives
$H/(1+64H)^2=1/b$ at
$\tau=(1+\sqrt{-5})/2,\sqrt{-10}/2$, respectively.
The number $64H/(1+64H)$ is one of $t,t'$ and its complement gives
$j(\tau)$ by $j_2(H)$ above. The two primitive equations of $\tau$
are $2\tau^2-2\tau+3=0$, $2\tau^2+5=0$. Their discriminants are
$-20,-40$. The conjugate has the same endomorphism ring and distinct
$j$ since the two $j$-values have respective minimal polynomials
\[
 X^2-1264000X-681472000,\qquad
 X^2-425692800X+9103145472000 .
\]
The reduced primitive forms are $(1,0,5),(2,2,3)$ and
$(1,0,10),(2,0,5)$ respectively, by $|B'|\le A'\le C'$
and $A'\le\sqrt{d/3}$ for a reduced form $(A',B',C')$.
By the CM reduction criterion the curves are ordinary in the first
residue blocks of Theorems~\ref{th:B}, \ref{th:C} and supersingular
in the second.

\section{The inert shifts and the product}\label{sec:inert}
At both inert parameters $S\equiv0\bmod p^2$ and
\[
 K\equiv r\eta p\bmod p^2,\qquad
 \eta=e\quad(d=20),\qquad \eta=-\leg5\quad(d=40),
\]
where $r$ is as in Section~\ref{sec:ordinary}. Indeed the Ramanujan
weights $1+k/r$ are given by Chan and Cooper \cite[Table 4]{CC},
at level two, $N=5$ with negative and positive parameters, respectively.
The reciprocal slopes are $20/3$ and $10$. Theorems 1 and 2 of
Chisholm, Deines, Long, Nebe and Swisher \cite{CD} apply to their
signature four model, which is exactly $E_t$. The numbers $\lambda$
are rational with real absolute value less than one, $p$ is unramified
in $L_0$, the reduction is good and $1/r,\lambda$ are units.
The weighted moment is $-\leg{1-\lambda}p\bmod p^2$. At $d=20$
this sign equals $e$ by $\leg{-5}=-1$. For $d=40$ use
$1-\lambda=80/81$. Thus \eqref{prod} gives
\[
 SC\equiv (1+Ar^2)p^2=Dp^2\pmod{p^3}.
\]
The correction $S(C-C^-)$ vanishes at this precision. Equations
\eqref{c2}, \eqref{t} give, modulo $p^2$,
\[
 C_2\equiv(2+1/\sigma)C-(1+u\eta/(2\sigma))p,\qquad
 T\equiv 2\sigma\lambda C+v\eta p.
\]
Substituting the last two rows of the ordinary coefficient table
proves both inert affine relations at each base. Determining $C$
modulo $p$ remains essential.

\section{Descent of the two determinants}\label{sec:descent}
We compare two rational Hodge structures of dimension two. Our use
of periods follows Gross \cite[Sections 3, 6, 7]{Gross}. We retain the
two de Rham generators separately to determine their relative scale.

\subsection{The Fermat factor}
Let $\cH$ be the kernel of the quadratic character of $k_0$ on units
modulo $d$, and $\cN=-\cH$. Its positive representatives are
\[
 \cH_{20}=\{1,3,7,9\},\qquad
 \cH_{40}=\{1,7,9,11,13,19,23,37\}.
\]
Set $a=|\cH|$, $b_0=a/2-1=1,3$ respectively. On $u^d+v^d=1$
take $x_h=h/d$, $y_h=\{4h/d\}$, $z_h=\{5h/d\}$,
$c_h=x_h+y_h-z_h$ for units $h$, using fractional parts.
The classes
\[
 \omega_h=u^{dx_h-1}v^{dy_h-d}\,du
\]
are the primitive orbit of the pair $(1,4)$. To see the factor
explicitly, the quotient has $X=u^d$, $Y=uv^4$ and $Y^d=X(1-X)^4$.
The deck transformations on the Fermat curve act on these classes
by the distinct characters $(h,4h)$. They are holomorphic for
$c_h=0$ by checking the order $d-dx_h-dy_h-1$ at infinity.
For $c_h=1$ the order is negative, with no residue since the next
term increases the order by $d$. Their beta integrals below show
nonvanishing. Their Hodge types are then $(0,1)$ by conjugating the
opposite characters. In fact the holomorphic pairs $(i,j)$ with
$i,j\ge1$, $i+j<d$ already give the genus $(d-1)(d-2)/2$.

The sum of the character projectors in this orbit is rational and
Galois invariant, since multiplication by every unit permutes the
orbit. It defines an isogeny factor $A_0$ of the Fermat Jacobian over
$\QQ$. Its $H^1$ is a line over $\QQ(\zeta_d)$, using the first
deck generator, and its subfield $k_0$ acts over $k_0$ since the
Galois action on this generator is cyclotomic. In the exterior power
of degree $a$ take the pair of components with all factors of one
$k_0$-embedding. The corresponding projector is the sum of the two
pure embedding projectors and is invariant. The resulting determinant,
with Tate twist $b_0$, is
\[
 \cM=(\textstyle\bigwedge^a_{k_0} H^1(A_0))(b_0),\qquad
 e_H=\bigwedge_{h\in\cH}\omega_h,\qquad e_N=\bigwedge_{h\in\cH}\omega_{-h}.
\]
Use increasing order on $\cH$ and its negative order on $\cN$.
Here and below de Rham generators suppress the common Tate basis.
Within each half the multisets $y_h,z_h$ consist of all reduced
fractions of respective denominators $d/4,d/5$ with equal
multiplicity within each list. Both sums are $a/2$. As
$\sum_{\cH}x_h=b_0$, the two carry counts are $b_0,a-b_0$.
Twisting subtracts $b_0$ from both Hodge indices. The types are
therefore $(2,0),(0,2)$, with $e_H$ on the first line.

\subsection{The elliptic factor and the character}
Put $B_0=\Res_{L_0/\QQ} E_t$ and
$\cD=\bigwedge^2_{k_0}H^1(B_0)$, again realized by the two pure
components. To justify the coefficient action, choose multiplication
by $\alpha\in\mathcal O_{k_0}$ on each cotangent with eigenvalue
$\alpha$. An endomorphism in characteristic zero is determined by its
derivative, so this action is defined over $L_0k_0$ and the two actions
are conjugate over $k_0$. Restriction of scalars gives an action on
$B_0$ over $k_0$ with the same eigenvalue on both cotangents.
Complex conjugation conjugates the coefficients. Thus $\cD$ descends
to $\QQ$, with types $(2,0),(0,2)$. Match the two coefficient fields
on the $(2,0)$ lines.

\begin{lemma}\label{des}
The determinants are isomorphic as absolute Hodge structures with
Galois action after twisting $\cD$ by a real quadratic character
$\vartheta$, possibly trivial, of positive squarefree radicand dividing
$10$ for $d=20$ and $30$ for $d=40$.
\end{lemma}
\begin{proof}
Every $k_0$-linear Betti map is Hodge by the matching types. Such
maps form a $k_0$-line $V$. The determinant projectors are made of
endomorphisms and alternating projectors. Using polarization to
identify $H^1(A_0)^\vee$ with $H^1(A_0)(1)$ embeds the Hom space
in the cohomology of $A_0^a\times B_0^2$ in degree $a+2$ and twist
$a-b_0=(a+2)/2$. Deligne's theorem and finite descent
\cite[Proposition 2.9 and Theorem 2.11]{Del} make these classes
absolute with finite Galois action. The coefficient actions transform
in the same way, so $V$ is stable. Over $k_0$ the finite image acts
by roots of unity in $k_0$, hence by $\pm1$. Complex conjugation acts
semilinearly. Its fixed vectors form a rational line, since for any
nonzero $v$ one can take $v+\bar v$ or, if that is zero,
$\sqrt{-d}\,v$. This line is stable under the full group, generated by
conjugation and the group over $k_0$. The resulting character is even.
A nonzero map on the line is invertible since it is a map of lines
over $k_0$.

At every prime outside $2,5$ for $d=20$ and $2,3,5$ for $d=40$
the Fermat curve has good reduction, and $L_0$ is unramified with both
elliptic factors good by the displayed discriminants. In particular
$A_0$ has good reduction by the N\'eron--Ogg--Shafarevich criterion,
since its rational auxiliary Tate module is a summand of that of
the Jacobian. All tensor projectors here are rational, so integral
invertibility of an isogeny or an alternator is unnecessary. Smooth proper
base change at an auxiliary prime different from the residue
characteristic makes the tensor Hom unramified. Its character is
therefore unramified there. Evenness rules out a negative radicand.
\end{proof}
For later use the isomorphism intertwines rational crystalline
Frobenius at each $p>5$, with the extra scalar $\vartheta(p)$.
Indeed over the character field the Hodge class is defined and the
varieties have good reduction. Blasius \cite[Sections 5.2--5.3]{Bl}
gives crystalline invariance there. Its de Rham matrix on the
untwisted pair is a rational matrix times a generator of the character
line, which can be taken as the square root of the radicand. The
extension at $p$ is unramified and the coefficient Frobenius multiplies
that root by $\vartheta(p)$. Explicitly, if the matrix is
$\sqrt{q}\,F_0$ with $q$ the radicand and $F_0$ rational, then
\[
 \Phi_{\cD}(\sqrt q\,F_0 v)=\sqrt q\, F_0\Phi_{\cM}v,\qquad
 \Phi_{\cD}F_0=\vartheta(p) F_0\Phi_{\cM}.
\]
Indeed $\vartheta(p)^{-1}=\vartheta(p)$. This recovers a single
Frobenius step over $\QQ_p$, even when the character is nontrivial
at $p$.

\section{Normalization by complex periods}
Write $\nu_i=dX/(2Y)$ and $\xi_i=(X+s_i)\nu_i$ for the projection
of $X\nu_i$ onto the opposite CM eigenline along $\nu_i$. The
coefficient $s_i$ belongs to $L_0$ since conjugating the CM action
also conjugates its eigenvalues. The generators
\[
 W_0=\sqrt5\,\nu_t\wedge\nu_{t'},\qquad
 Z_0=\sqrt5\,\xi_t\wedge\xi_{t'}
\]
are rational in de Rham cohomology, since interchanging the factors
changes both signs. Put $D_I=\prod_{h\in I}z_h^{c_h}$ and
$G_I=\prod_{h\in I}\Gamma(x_h)$ for $I=\cH,\cN$.
\begin{lemma}\label{ratio}
After suppressing the common character factor, the map of
Lemma~\ref{des} sends $e_H,e_N$ to $\alpha W_0,\beta Z_0$ with
\[
 \frac{\alpha}{\beta}=-A_d\frac{D_{\cN}}{D_{\cH}},
 \qquad A_d=d\,|\Delta_t\Delta_{t'}|^{1/6}
 =\begin{cases}5&d=20,\\20/9&d=40.\end{cases}
\]
\end{lemma}
\begin{proof}
The pure components correspond under the map because it is linear
over $k_0$. Integrating $\omega_h$ on the real path $u:0\to1$ gives
$\mathrm B(x_h,y_h)/d$ by $X=u^d$. Its deck translates generate
the cellular one-chains of the inverse image of the segment $[0,1]$
under $u^d$. The complementary components are disks, as the complementary
base disk has a single branch point at infinity. Thus rational
cycles have beta periods multiplied by cyclotomic factors, conjugate
for $h$ and $-h$. This remains true for determinants by expansion
and the chosen order. Take a nonzero conjugation-fixed rational cycle
in the dual of the untwisted determinant. Such a line exists because
conjugation interchanges the two distinct Hodge types. Its real
periods are nonzero, as the two multipliers are conjugate and cannot
both vanish. They have the same real multiplier. The period ratio is
\[
 \frac{\prod_{\cH}\mathrm B(x_h,y_h)}
 {\prod_{\cN}\mathrm B(x_h,y_h)}
 =\frac{D_{\cN}}{D_{\cH}}\frac{G_{\cH}}{G_{\cN}},
\]
since $\Gamma(x_h+y_h)=z_h^{c_h}\Gamma(z_h)$ and the $y,z$ lists
match on the two halves.

Uniformize each elliptic curve with $\nu_i=dz$, and let $J_i$ be
twice the area of its lattice. Then $X=\wp(z)+\mathrm{constant}$
and $\xi_i$ is cohomologous to $\kappa_i\,d\bar z$. For a positive
basis $\lambda_1,\lambda_2$ the quasi-period relation gives
\[
 2\pi\mathrm i=\lambda_1\int_{\lambda_2}\xi_i
                -\lambda_2\int_{\lambda_1}\xi_i
             =-\mathrm i J_i\kappa_i .
\]
Consequently $Z_0$ represents $(2\pi)^2\overline{W_0}/(J_tJ_{t'})$.
The Tate twist is odd and the character even, so the paired
elliptic cycle is anti-invariant. The period of $\overline{W_0}$ is
the negative of that of $W_0$. Cancelling common Tate and character
periods gives
\[
 \alpha/\beta=-(D_{\cN}/D_{\cH})(G_{\cH}/G_{\cN})(2\pi)^2/(J_tJ_{t'}).
\]
Write the two lattices as $\Omega_i\mathcal I_i$ with ideals in
the two different classes. Then $J_i=|\Omega_i|^2 N(\mathcal I_i)\sqrt d$.
The lattice discriminant is homogeneous of degree $-12$ and
$\bar{\mathcal I}_i=N(\mathcal I_i)\mathcal I_i^{-1}$. Thus
the Chowla--Selberg formula in \cite[Section 3]{Gross}, with class
number and number of units both two, gives
\begin{align*}
 (J_tJ_{t'})^{12}
 &=\frac{d^{12}}{|\Delta_t\Delta_{t'}|^2}
 \prod_i|\Delta(\mathcal I_i)\Delta(\mathcal I_i^{-1})|\\
 &=\frac{d^{12}}{|\Delta_t\Delta_{t'}|^2}
 (2\pi/d)^{24}(G_{\cH}/G_{\cN})^{12}.
\end{align*}
Take the positive twelfth root and use $\Delta_t\Delta_{t'}=(\lambda/4)^3$.
\end{proof}

\section{A single Frobenius step}
Use crystalline pullback $\Phi$ on each first cohomology. Write
$x^*,y^*,z^*,c^*$ for the data at $ph\bmod d$, omitting the index
$h$ on unstarred quantities. Denote by $\Gamma_p$ Morita's continuous
gamma function with $\Gamma_p(n)=(-1)^n\prod_{1\le i<n,p\nmid i}i$
for positive integers $n$.
\begin{lemma}\label{coef}
The coefficient on the Fermat curve is
\[
 \Phi\omega_h=(-1)^{1+c}p^{1-c}
 \frac{(z^*)^{c^*}}{z^c}
 \frac{\Gamma_p(1-x^*)\Gamma_p(1-y^*)}{\Gamma_p(1-z^*)}\,\omega_{ph}.
\]
\end{lemma}
\begin{proof}
With $b_k(y)=(1-y)_k/k!$, $A'=\lfloor px\rfloor$, $D'=\lfloor py\rfloor$,
the coefficient limit of Coleman as stated in
\cite[Lemma 4.1]{Kash} is $\lim_{k\to-x}p b_k(y)/b_{pk+A'}(y^*)$
through nonnegative integers. Here the Fermat exponents are $dx,dy$
with sum different from $d$ and $p\nmid d$, as required.
Put $N=pk+A'$ and $\delta=\lfloor(A'+D')/p\rfloor$.
In the numerator of $b_N(y^*)$ the factors divisible by $p$
are $j-y^*$ with $j+D'$ a multiple of $p$. Their product is
$p^{k+\delta}(1-y)_{k+\delta}$. The denominator contributes
$p^kk!$. The quotient of the remaining unit products equals
\[
 \frac{\Gamma_p(1-y^*+N)\Gamma_p(1)}
 {\Gamma_p(1-y^*)\Gamma_p(1+N)}.
\]
Since $N\to-x^*$, inversion and cancellation give
\[
 -p^{1-\delta}(1-x-y)^{-\delta}
 \frac{\Gamma_p(1-y^*)\Gamma_p(1-x^*)}{\Gamma_p(1-x^*-y^*)}.
\]
Now $A'+D'=pc+\lfloor pz\rfloor-c^*$, and $p>5$ ensures
$z,z^*$ are units except possibly $p=7$ dividing a numerator of
$z$ or $z^*$ for denominator eight. When $\delta=c$ and $c^*=1$,
use $\Gamma_p(1-z^*)=z^*\Gamma_p(-z^*)$ for a unit $z^*$.
If $z^*$ is a nonunit then $\lfloor pz\rfloor=0$ since
$z^*=pz-\lfloor pz\rfloor$. With $c^*=1$ this forces
$c=1$, $\delta=0$ and $z^*/z=p$. In this case
$\Gamma_p(1-z^*)=-\Gamma_p(-z^*)$ supplies the factor $+p$.
When $c^*=0$ no gamma shift is needed. For $c=\delta=1$
the factor $1-x-y=-z$ gives the remaining sign, also for nonunit $z$.
\end{proof}

Put $\Pi=\prod_{h\in\cH}n_h(d)!$, $G=\prod_{h\in\cH}\Gamma_p(h/d)$.
Let $s_p$ be the permutation sign of multiplication on $\cH$ by
$p$ at split primes and by $-p$ at inert primes. Define
\[
 \rho_p=\begin{cases}
 (-1)^{a(1/5)+a(2/5)}&d=20,\\1&d=40,
 \end{cases}
\]
where $a(x)$ again denotes the positive representative modulo $p$.
At an inert prime multiply Lemma~\ref{coef} over $\cH$, and at
a split prime over $\cN$. In both cases the output indices run
over $\cN$, so the $x$ product is $G$. The $y$ and $z$ products
give $\rho_p$ by $\Gamma_p(x)\Gamma_p(1-x)=(-1)^{a(x)}$
from the gamma recurrence and continuity. At $d=20$ the quarters
occur twice and the fifths once. At $d=40$ both lists occur twice.
The sign from the odd carry count is negative. Removing $p^{b_0}$
from the twist gives, since $a-2b_0=2$,
\begin{align}
 \Phi_{\cM} e_H&=-p^2s_p\rho_p(D_{\cN}/D_{\cH})G e_N
                         &&\text{(inert)},\label{infr}\\
 \Phi_{\cM} e_N&=-s_p\rho_p G e_N
                         &&\text{(split)}.\label{spfr}
\end{align}
For inert $p$ write $jp\equiv-h\bmod d$ with $j\in\cH$.
Then $a(h/d)=n_j(d)+1$ and $\sum n_j(d)=b_0p-(a-b_0)$
is even. Hence $G\equiv\Pi\bmod p$. For split $p$ take
$jp\equiv h\bmod d$. Then $a(h/d)=p-n_j(d)$, and
$(-1)^{p-n_j}(p-n_j-1)!\equiv1/n_j!\bmod p$ by Wilson.
Thus $G\equiv\Pi^{-1}\bmod p$ at split primes.

\section{Cartier coefficients and determination of the character}\label{sec:cartier}
Let $P_n$ be the Legendre polynomial with $n=\lfloor p/4\rfloor$.
For $i=t,t'$ put
\[
 H_i=[X^{p-1}]f_i(X)^m,\qquad B_i=[X^{p-2}]f_i(X)^m.
\]
We first translate the determinant to these coefficients.

\begin{proposition}\label{cartier}
Writing $\chi=\leg5$, we have in $\Fp$
\[
 \begin{array}{ll}
 B_tB_{t'}\Pi=A_d s_p\rho_p\vartheta(p)\chi&\text{at inert primes},\\
 H_tH_{t'}\Pi=-s_p\rho_p\vartheta(p)\chi&\text{at split primes}.
 \end{array}
\]
\end{proposition}
\begin{proof}
On the elliptic determinant put $V_{\cD}=p^2\Phi_{\cD}^{-1}$,
the exterior product of the individual Verschiebung operators.
At inert primes \eqref{infr} and Lemma~\ref{ratio} imply
\[
 \Phi_{\cD}W_0=p^2s_p\rho_p\vartheta(p)G Z_0/A_d,\qquad
 V_{\cD} Z_0=A_ds_p\rho_p\vartheta(p)G^{-1} W_0 .
\]
These coefficients are in $\QQ_p$. In the split case \eqref{spfr}
gives $\Phi_{\cD}Z_0=-s_p\rho_p\vartheta(p)G Z_0$.
The vectors $W_0,Z_0$ are isotropic and have nonzero rational
cup pairing by duality on each elliptic curve. Write
$\Phi_{\cD}Z_0=cZ_0$ and $\Phi_{\cD}W_0=a'W_0+b'Z_0$.
The multiplier on this degree-two pairing is $p^2$. Pairing the
images with each other and the second image with itself gives
$a'c=p^2$ and $2a'b'=0$, respectively. Hence $b'=0$ and
$V_{\cD}W_0=-s_p\rho_p\vartheta(p)G W_0$.

To reduce the formulas, work over an unramified extension splitting
the coefficient fields. The CM projections are integral since
the endomorphisms extend by good reduction and the eigenvalue
difference for $\sqrt{-d}$ is a unit. The differential $X\nu_i$
represents an integral de Rham class since its double pole at
infinity has integral exact principal part. In the parameter
$u=-X/Y$ one has $\nu_i=(1+O(u^2))\,du$ and
$X\nu_i=(u^{-2}+O(1))\,du$, with polar part $d(-1/u)$.
In particular $\nu_i$ has nonzero reduction and $W_0$ is primitive
since $\sqrt5$ is a unit. On each $H^1$ over the Witt ring, with
coefficient Frobenius $\sigma$, adjunction reads
\[
 \langle\Phi v,w\rangle=\sigma\langle v,p\Phi^{-1}w\rangle.
\]
Perfection of the pairing makes $p\Phi^{-1}$ integral. On these
classes its reduction is the Cartier operator. Indeed Frobenius
on the reduced de Rham complex kills differentials and raises
transition functions to the $p$th power. Cup adjunction then uses
$\operatorname{res}(g^p\omega)=\operatorname{res}(g\mathcal C\omega)^p$
for Cartier $\mathcal C$, which follows by selecting the exponents
$pj-1$ in the Laurent series. Exact local polar corrections contribute
zero because $d(g^p)=0$. This gives the claimed adjoint, since
Frobenius multiplies the pairing by $p$ before reduction.

Now $\nu_i=f_i(X)^m\,dX/(2Y)^p$ in the residue field and
$1+3m<2p-1$. Thus Cartier takes $\nu_i$ to $H_i^{1/p}\nu_i$
and $X\nu_i$ to $B_i^{1/p}\nu_i$. At inert primes it kills
$\nu_i$ by supersingularity, so the second formula applies to
$\xi_i$ as well. After splitting the abelian variety, the two
projections commute with absolute Cartier by naturality. The
products of coefficients belong to $\Fp$. Inverse Frobenius on
$\sqrt5$ contributes $\chi$, with no additional permutation
of factors. The two reductions of $G$ prove the proposition.
\end{proof}

\subsection{Five exact tests of a finite character}
At inert primes the expansion of $f_t^m$ yields
\[
 B_t=\sum_{0\le2j\le m-1}\frac{m!}{j!(j+1)!(m-1-2j)!}(t/4)^{j+1}.
\]
Use $t^2=t-\lambda/4$ to reduce powers by
$(a'+b't)t=-b'\lambda/4+(a'+b')t$.
The norm of $a'+b't$ is $a'^2+a'b'+b'^2\lambda/4$.
These operations give
\[
\begin{array}{cc|rrrrrr}
 d&p&B_t&B_tB_{t'}&\Pi&s_p&\rho_p&\vartheta(p)\\\hline
 20&11&9+4t&6&1&+&+&-\\
 20&13&4&3&7&-&-&+\\
 40&31&25&5&28&+&+&+\\
 40&61&35&5&14&+&+&+\\
 40&73&37+72t&34&64&+&+&-
\end{array}
\]
For $d=20$ the sign vectors $(\leg2,\leg5)$ are $(-,+),(-,-)$.
For $d=40$ the vectors $(\leg2,\leg3,\leg5)$ are
$(+,-,+),(-,+,+),(+,+,-)$. They are bases over $\mathbb F_2$
under the identification $-1\leftrightarrow1$.
Lemma~\ref{des} therefore implies throughout the admitted range
\[
 \vartheta(p)=\leg{10}\ (d=20),\qquad
 \vartheta(p)=\leg5\ (d=40).
\]
Only this finite character determination uses the five tests.

\subsection{From Cartier to the reciprocal weight}
The expansion
\[
 H_t=\sum_{j=0}^n\frac{m!}{j!^2(m-2j)!}(t/4)^j=P_n(1-2t)
 \quad\text{in }\Fp[t]
\]
follows from the ratio $(m-2j)(m-2j-1)/(4(j+1)^2)$, since
$\{-n,n+1\}=\{1/4,3/4\}$ in $\Fp$.
In particular $H_{t'}=(-1)^nH_t$. By \eqref{clausen},
$S=P_n(w)^2\bmod p$. The primitive of the same polynomial gives
\[
 C=P_n(w)^2-\frac{\lambda}{\sigma}P_n'(w)^2\quad\text{in }\Fp.
\]
Indeed for $y=P_n(u)$ and $\nu=n(n+1)$ the Legendre equation gives
\[
 \frac{d}{du}\left((1-u^2)^2 y'^2+\nu(1-u^2)y^2\right)=-2\nu uy^2 .
\]
Integrate from $1$ to $w$, set $z=1-u^2$, divide by $\nu\lambda$
and use $\nu=-\sigma\bmod p$. The polynomial integral in $z$
divides by at most $n+1<p$, and $h_{p-1}/p$ vanishes modulo $p$.

At an inert prime $H_t=H_{t'}=0$. Comparing coefficients in the
two expansions above gives
\[
 B_t=\frac{m+2}{4}\int_0^t H_s\,ds-\frac t2H_t
     =2t(1-t)H_t'=-\lambda P_n'(w).
\]
For the middle equality use $(t(1-t)H_t')'=\sigma H_t$ and
$(m+2)/(4\sigma)=2\bmod p$. Thus
$B_tB_{t'}=(-1)^{n-1}\lambda^2P_n'(w)^2$.
At split primes the ordinary transfer gives $C=DS\bmod p$.
Consequently, with $\delta_p=(-1)^n s_p\rho_p\vartheta(p)\chi$,
Proposition~\ref{cartier} proves a common normalization:
\begin{equation}\label{unified}
 C\Pi\equiv\begin{cases}
 -D\delta_p&\text{split},\\
 A_d\delta_p/(\sigma\lambda)&\text{inert}
 \end{cases}\pmod p.
\end{equation}

\section{The factorial tables}\label{sec:finish}
Write $n_i=n_i(d)$, $F_i=n_i!$, $r=p\bmod d$ and define
\[
 b_{ij}=\begin{cases}1&n_i-n_j=n_{i-j},\\
 1-(((i-j)r)\bmod d)/d&n_i-n_j=n_{i-j}+1 .
 \end{cases}
\]
Indeed $(n_i-n_j)!\equiv b_{ij}F_{i-j}\bmod p$ since the extra
factor if present is $n_{i-j}+1$. Wilson gives
$F_iF_{d-i}=(-1)^{n_i+1}$ in $\Fp$.
For $d=20$ the denominator of $R_{20}$ is
$F_1F_3 F_9 F_7 b_{10,1}b_{10,3}$ modulo $p$. Thus
$R_{20}\Pi=(-1)^{m+1}/(b_{10,1}b_{10,3})$.
For $d=40$ expansion before Wilson gives
\[
 R_{40}=\frac{F_{20}^2 F_3F_{17}}{F_7F_9F_1F_{19}F_{13}F_{11}}
 \frac{b_{19,2}}{b_{20,7}b_{20,9}b_{3,1}}\quad\text{in }\Fp .
\]
The complements of $20,3,17$ give
$R_{40}\Pi=(-1)^{1+m-n_3-n_{17}}b_{19,2}/(b_{20,7}b_{20,9}b_{3,1})$.
For clarity here are all rational factors, with the signs taken for
$p\equiv r\bmod 2d$:
\[
\resizebox{0.975\linewidth}{!}{$\begin{array}{c|rrrrrrrr}
 r\ (d=20)&1&3&7&9&11&13&17&19\\ \hline
 \delta_p&+&-&-&+&-&+&+&-\\
 R_{20}\Pi&-1&1&1&-1&400/3&-400/27&-400/7&400/63\\[3pt]
 r\ (d=40)&1&7&9&11&13&19&23&37\\\hline
 \delta_p&+&-&+&+&-&+&-&-\\
 R_{40}\Pi&-1&1/3&7/3&13/17&19/17&-37/2&1&11/6
\end{array}$}
\]
\[
\resizebox{0.975\linewidth}{!}{$\begin{array}{c|rrrrrrrr}
 r\ (d=40)&3&17&21&27&29&31&33&39\\\hline
 \delta_p&+&+&-&+&-&-&+&-\\
 R_{40}\Pi&-1600/7&-24800/741&1600/63&-800/117&
 -800/11&-800/171&-800/77&13600/143
\end{array}$}
\]
To check the signs, multiplication on $\cH_{40}$ has order dividing
four, hence an even permutation on eight elements. On $\cH_{20}$
it is odd exactly for multiplication by $3,7$.
For $d=20$ use $a(j/5)=(j+vp)/5$ with $v\in\{1,2,3,4\}$
satisfying $vp\equiv-j\bmod5$. Changing $p$ by $20$ reverses
both $(-1)^n$ and $\leg2$, preserving $\delta_p$.
For $d=40$ the sign of $R_{40}\Pi$ also stays fixed since
$20-3-17=0$. The floor carries depend only on $r$.
All factors in the denominators before simplification are units
whenever the carry formula is used since $1\le n_{i-j}+1<p$.
For the final $a_r$ at $d=40$, the additional denominator primes
$7,11,13,17,19,31,37$ can only cause difficulty in the corresponding
residue class. Inspection of those seven classes shows none occurs
in its own denominator. The same check at $d=20$ needs only $3,5$,
with $3$ treated separately.

Divide \eqref{unified} by the displayed factors. At $d=20$ the
two multipliers of $\delta_p$ are $-8/5$ and $-320/3$.
At $d=40$ they are $49/15$ and $960$. These give exactly the
stated tables. In particular at $d=20$ the four inert coefficients
are units, so $SC\equiv8p^2/5\bmod p^3$ gives the multipliers
$8/(5a_r)=2,2/9,6/7,2/21$ of $p^2/R_{20}$. This proves
Theorems~\ref{th:B} and \ref{th:C}.

\section{Scope and reproducibility}
The comparison concerns the two specified pairs of elliptic curves.
In higher class number the corresponding determinant has a different
Hodge type, so the period normalization here does not supply such an
extension. No priority claim for the underlying prime-length moment
inputs is made.

\subsection{Code and reproducibility}
The reproducibility archive, including the source code, test vectors and reference outputs, is deposited at Zenodo: \href{https://doi.org/10.5281/zenodo.25756211}{doi:10.5281/zenodo.25756211}.

The accompanying Python program \texttt{weighted.py} checks 1,286
individual congruences at admissible primes through 601 by integer
binomial summation. The program \texttt{determinant.py} recomputes
both lifts of each table modulo $2d$ with exact fractions and checks
the two determinant formulas at every prime from $7$ to $997$ by
coefficient extraction or the unweighted sum. Both require Python 3.9
or later. The symbolic check \texttt{ramified.py} uses SymPy for the
coordinate changes. A separate CUDA run on an NVIDIA GeForce RTX 3050
Laptop GPU, compared by digest with \texttt{compare.py}, includes
the five moments $S,K,C,C_2,T$ on the three bases for primes from
$5$ through $1200$ when the base is a unit. The checks are finite
and do not validate the comparison of realizations.

\section{Provenance statement}
This manuscript develops earlier joint work with substantial assistance
from OpenAI's ChatGPT and Codex in the derivations, source searches,
adversarial checks, programming and exposition. Independent human
review of this version, particularly the descent and the crystalline
comparison, is pending. No formal proof verification is claimed.


\begin{thebibliography}{99}
\bibitem{AIMS} Z.-H. Sun, \emph{Supercongruences involving Ap\'ery-like numbers and binomial coefficients}, AIMS Math. \textbf{7} (2022), 2729--2781.
\href{https://doi.org/10.3934/math.2022153}{doi:10.3934/math.2022153}.
\bibitem{SY} Z.-H. Sun and D. Ye, \emph{Supercongruences involving products of three binomial coefficients via Beukers' method}, Results Math. \textbf{80} (2025), article 143.
\href{https://doi.org/10.1007/s00025-025-02451-0}{doi:10.1007/s00025-025-02451-0}. We use the numbering in \href{https://arxiv.org/abs/2408.09776v4}{arXiv:2408.09776v4}.
\bibitem{SunII} Z.-H. Sun, \emph{Congruences involving the products of three binomial coefficients II}, \href{https://arxiv.org/abs/2611.16834v2}{arXiv:2611.16834v2} (2026).
\bibitem{Zudilin} W. Zudilin, \emph{Ramanujan-type supercongruences}, J. Number Theory \textbf{129} (2009), 1848--1857.
\bibitem{SunW} Z.-H. Sun, \emph{Ramanujan-type supercongruences involving $\binom{2k}k^2\binom{4k}{2k}$}, \href{https://hexagonmath.org/2612.10579v1}{Hexagon 2612.10579v1} (2026).
\bibitem{transfer} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Multiplier transfer and exact denominators for cubic and quartic factorial sums}, \href{https://hexagonmath.org/2612.09021v1}{Hexagon 2612.09021v1} (2026).
\bibitem{prefix} V. Men{\dj}u\v{s}i\'c and S. Pineda Montoya, \emph{Integral difference quotients and cubic Fricke supercongruences}, \href{https://arxiv.org/abs/2612.30971v1}{arXiv:2612.30971v1} (2026).
\bibitem{Earlier} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Supercongruences for Ap\'ery-like sequences and truncated periods},
\href{https://hexagonmath.org/2612.08173v1}{HexagonMath 2612.08173v1} (2026).
\bibitem{PM19} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Reciprocal weights for cubic and sextic periods and a comparison with the Fermat curve of degree nineteen},
\href{https://hexagonmath.org/2612.09029v1}{HexagonMath 2612.09029v1} (2026).
\bibitem{Ogus} A. Ogus, \emph{A $p$-adic analogue of the Chowla--Selberg formula}, Lecture Notes in Math. \textbf{1454}, Springer, 1990, 319--341.
\bibitem{Fujita} K. Fujita, \emph{An analogue of Ogus's theorem for certain hypergeometric curves}, Public conference abstract, Chiba University, July 14, 2025. \href{https://sites.google.com/faculty.gs.chiba-u.jp/hgnt}{Program and abstract}.
\bibitem{Beu} F. Beukers, \emph{Supercongruences using modular forms},
Algebra Number Theory \textbf{20} (2026), 1727--1768. \href{https://doi.org/10.2140/ant.2026.20.1727}{doi:10.2140/ant.2026.20.1727}. Numbering and Appendix C as in \href{https://arxiv.org/abs/2403.03301v3}{arXiv:2403.03301v3}.
\bibitem{CC} H. H. Chan and S. Cooper, \emph{Rational analogues of Ramanujan's series for $1/\pi$}, Math. Proc. Cambridge Philos. Soc. \textbf{153} (2012), 361--383.
\href{https://doi.org/10.1017/S0305004112000254}{doi:10.1017/S0305004112000254}.
\bibitem{CD} S. Chisholm, A. Deines, L. Long, G. Nebe and H. Swisher,
\emph{$p$-Adic analogues of Ramanujan type formulas for $1/\pi$},
Mathematics \textbf{1} (2013), 9--30.
\href{https://doi.org/10.3390/math1010009}{doi:10.3390/math1010009}.
\bibitem{Del} P. Deligne, \emph{Hodge cycles on abelian varieties}, notes by J. S. Milne,
in \emph{Hodge Cycles, Motives, and Shimura Varieties}, Lecture Notes in Math. \textbf{900},
Springer, 1982, 9--100. \href{https://www.jmilne.org/math/Documents/Deligne82.pdf}{Electronic edition}.
\bibitem{Bl} D. Blasius, \emph{A $p$-adic property of Hodge classes on abelian varieties},
in \emph{Motives}, Proc. Sympos. Pure Math. \textbf{55}, Part 2, AMS, 1994, 293--308.
\href{https://archive.mpim-bonn.mpg.de/id/eprint/3859/1/preprint_1992_59.pdf}{Author's preprint}.
\bibitem{Gross} B. H. Gross, \emph{On the periods of abelian varieties},
\href{https://arxiv.org/abs/2005.04194}{arXiv:2005.04194} (2020).
\bibitem{Kash} T. Kashio, \emph{Note on Coleman's formula for the absolute Frobenius on Fermat curves}, Ann. Inst. Fourier \textbf{74} (2024), 1229--1250.
\href{https://doi.org/10.5802/aif.3615}{doi:10.5802/aif.3615}.
\end{thebibliography}
\end{document}